\documentclass{amsart}
\usepackage[a4paper,top=2cm,bottom=2cm,left=3cm,right=3cm,heightrounded,marginparwidth=3.5cm,marginparsep=.2cm,centering]{geometry}
\usepackage{amsmath,amssymb}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}[section]

\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\newcommand{\F}{\mathbb F}

\newcommand{\Z}{\mathbb Z}
\newcommand{\et}{\mathrm{\acute et}}

\title[Frobenius crossings and compatible covers]{Frobenius crossings and compatible covers of curves}
\author{Lucas Duchet-Annez}
\thanks{ORCID: \href{https://orcid.org/0009-0000-3038-308X}{0009-0000-3038-308X}}
\hypersetup{pdftitle={Frobenius crossings and compatible covers of curves},pdfauthor={Lucas Duchet-Annez}}
\begin{document}
\begin{abstract}
Let two finite maps from a smooth projective curve to a pointed curve be jointly birational onto their image. We give an intersection-theoretic bound on their joint geometric fundamental group image and hence on the monodromy of finite \'etale covers whose two pullbacks are isomorphic. For a correspondence reducing to a Frobenius graph and its transpose, the bound is expressed in terms of the number of actual crossings in the source model, not just the number of fixed points in the target. An example in residue characteristic seven attains the bound. A second example with unequal projection degrees has the same nontrivial compatible double cover.
\end{abstract}
\maketitle
\tableofcontents

\section{Introduction}

Let \(X\) be a smooth projective connected curve over an algebraically
closed field of characteristic zero and \(U\subset X\) a nonempty
open subscheme. For a correspondence \(s,t:C\rightrightarrows X\)
write \(V=s^{-1}U\cap t^{-1}U\).
A finite \'etale cover \(Z\to U\) will be called \emph{compatible}
if \(s^*Z\) and \(t^*Z\) are isomorphic over \(V\). Compatibility does not
include any choice of isomorphism, and does not require coherence for
iterations of the correspondence.

For comparison, Krishnamoorthy \cite{Kr} studies the dynamics of
correspondences without a core, with particular emphasis on
\'etale correspondences. Here both projections may ramify. Our
question concerns a single cover of the common target, and the
test for compatibility takes place on the common open \(V\).

There are two related questions: how large is the image of
\(\pi_1^\et(V)\) in \(\pi_1^\et(U)^2\), and which finite monodromy
groups occur for compatible covers? The second question can be
bounded by the first because a compatible cover identifies the two
permutation representations on the image of \(\pi_1^\et(V)\).
The index calculation in Section~\ref{sec:bound} is an application of the
intersection-theoretic argument underlying Nori's weak Lefschetz
bound. For a nodal image and \(U=X\), its numerical expression
is Nori's bound \cite[Proposition~5.4]{Nori}; see also
\cite[Sections~1.1--1.2]{BC}. We use the product structure to account for
ramification at the punctures.

Our main application (Section~\ref{sec:crossings}) concerns correspondences
over a discrete valuation ring whose reduction has components
mapping to a Frobenius graph and its transpose. Some of the
intersections in the image may separate in the source. It is the
number remaining in the source that enters the bound. In
Section~\ref{sec:examples} we realize equality with a genus-two target in
residue characteristic seven and construct an additional
correspondence with unequal degrees. In the first example just \(46\)
of the \(78\) graph intersections survive in the source. The bound
gives index two, attained by a compatible connected double cover.
The second correspondence has degrees \(9\) and \(57\), beyond
the two-graph case. Theorem~\ref{thm:examples} shows that in both
examples every compatible cover of the proper geometric target
is trivialized by the same double cover.

\section{An index bound}\label{sec:bound}

In this section \(k\) is algebraically closed of characteristic zero.
Let \(s,t:C\rightrightarrows X\) be nonconstant morphisms of smooth
projective connected \(k\)-curves, of degrees \(d_s,d_t\). Suppose
\((s,t)\) is birational onto its reduced image \(D\subset X\times X\).
Let \(B=X\setminus U\), \(b=\#B\), and put
\[
  \Pi=\pi_1^\et(U),\qquad
  H=\operatorname{im}\bigl(\pi_1^\et(V)\longrightarrow\Pi\times\Pi\bigr).
\]
Choose geometric base points and paths to identify the two factors;
the index and the assertions below do not depend on these choices.

\begin{theorem}\label{thm:index}
Put \(J=2g(C)-2-(d_s+d_t)(2g(X)-2+b)\).
If \(J>0\), then
\[
          [\Pi\times\Pi:H]\le \frac{D^2}{J}.
\]
In particular the monodromy group of every compatible finite \'etale
cover has order at most \(D^2/J\).
\end{theorem}

\begin{proof}
Let \(G\) be a finite quotient of \(\Pi\), of order \(n\), and
\(Y\to X\) the smooth projective compactification of the connected
\(G\)-torsor over \(U\). Write \(f:Y\times Y\to X\times X\).
If \(m\) is the order of the image of \(H\) in \(G^2\), then every
connected component of the product torsor pulled back to \(V\)
has degree \(m\). Let \(E\subset Y\times Y\) be the reduced closure
of the image of one such component. Since \(C\to D\) is birational,
the component is birational to \(E\). In particular
\(f_*[E]=m[D]\), the normalization \(\widetilde E\) has degree \(m\)
over \(C\), and its two degrees over \(Y\) are \(md_s/n\) and \(md_t/n\).
By Riemann--Hurwitz,
\[
  2g(Y)-2 \le n(2g(X)-2+b),\qquad
  2g(\widetilde E)-2\ge m(2g(C)-2).
\]
Adjunction and \(p_a(E)\ge g(\widetilde E)\) give
\[
  E^2\ge 2g(\widetilde E)-2-(md_s/n+md_t/n)(2g(Y)-2)\ge mJ.
\]
Also \(D^2\ge J+(d_s+d_t)b>0\) by adjunction on \(X\times X\).
The projection formula and Hodge index theorem give
\[
  m^2(D^2)^2=(E\cdot f^*D)^2\ \ge\ E^2 n^2D^2
                         \ \ge\ mJ\,n^2D^2 .
\]
Thus \(n^2/m\le D^2/J\). The finite quotients \(G^2\) taken here are
cofinal among finite quotients of the product. Because \(H\) is
closed, the index is the supremum of the indices of its finite
images. This proves the index bound. If \(G\) is the faithful
permutation image of a compatible cover, the image of \(H\) in
\(G^2\) is contained in the graph of conjugation by a permutation:
the second component of each pair is determined by the first.
Then \(m\le n\), so \(n\le n^2/m\).
\end{proof}

\begin{remark}
For an individual quotient \(G\), one may replace \(b\) in the
calculation by \(\sum_{x\in B}(1-1/e_x)\), where \(e_x\) is its inertia
order. When \(B=\varnothing\), the identity
\(J=D^2-2(p_a(D)-g(C))\) shows exactly how the bound relates to
the normalization defect in Nori's argument. The proof does not
assume that \(D\) is nodal.
\end{remark}

\section{Specialization to two Frobenius graphs}\label{sec:crossings}

Let \(R\) be a discrete valuation ring with fraction field of
characteristic zero and residue field \(\F_q\). Suppose that \(X\) has
a smooth proper model \(\mathcal X\) over \(R\), with geometrically
connected fibres, and that \(C\) has a proper flat model \(\mathcal C\)
with both maps to \(\mathcal X\). Assume \(C\) is smooth and
geometrically connected and that the special fibre of \(\mathcal C\)
is reduced with exactly two components, each mapping isomorphically
to one of \(\Gamma_F,\Gamma_F^{\mathrm t}\) under \((s,t)\).
Here \(F\) denotes the \(q\)-power Frobenius endomorphism of
\(\mathcal X_{\F_q}\). All generic curve invariants and all fundamental
groups are geometric. Let \(N\) count the geometric points where the
two components of the source meet and write
\[
       M=\#\mathcal X_{\F_q}(\F_{q^2}),\qquad
       L=2q(g(X)-1)+(q+1)b .
\]

\begin{corollary}\label{cor:crossing}
Under these hypotheses \(N=g(C)-2g(X)+1\le M\).
The degrees of both maps on the generic fibre are \(q+1\).
If \(N>L\), then
\[
        [\Pi\times\Pi:H]\le
           \frac{M-2q(g(X)-1)}{N-L}.
\]
In particular, when \(U=X\) and \(N=M>L\), the joint geometric
fundamental group map is surjective and every compatible cover is
trivial.
\end{corollary}

\begin{proof}
The source intersection is a closed subscheme of the intersection
of the two graphs: it embeds in the first component and the
restriction to the other factors through its graph. The graph
intersection is the reduced fixed scheme of \(F^2\); the differential
of \(F^2\) is zero, so it is transverse, and has \(M\) geometric points.
The exact sequence of the union, together with constancy of Euler
characteristic, gives \(g(C)=2g(X)+N-1\).
Specializing the proper pushforward of \([\mathcal C_{\operatorname{Frac}R}]\)
gives the sum of the two graph cycles with multiplicity one
\cite[Tag~\href{https://stacks.math.columbia.edu/tag/0H4M}{0H4M}]{Stacks}.
Since the generic pushforward is its degree over the image times
the image cycle, this degree is one. The two projection degrees
are \(q+1\) by the same calculation applied to the projections.
The closure of the generic image is a Cartier divisor on the regular
relative surface \(\mathcal X\times_R\mathcal X\), with special cycle
\(\Gamma_F+\Gamma_F^{\mathrm t}\). Its fibrewise self-intersection is
constant. Each graph has normal bundle \(F^*T_{\mathcal X_{\F_q}}\),
up to exchange of factors. Hence
\[
           D^2=2M-4q(g(X)-1),\qquad J=2(N-L).
\]
Apply Theorem~\ref{thm:index}. In the last case the index bound is one,
and the monodromy bound is also one.
\end{proof}

\section{Examples in residue characteristic seven}\label{sec:examples}

We construct the ramified correspondences before passing to the
quotient by an involution. This lets us keep track of the
intersections that really occur in the source, as well as of the
compatible cover.

\begin{theorem}\label{thm:examples}
Over \(R=\Z_{(7)}\) there exist a smooth proper genus-two curve
\(\mathcal X\), a connected \'etale double cover \(\mathcal Y\to\mathcal X\),
and two normal proper flat correspondences on \(\mathcal X\) with
smooth geometrically connected generic fibres. Their respective pairs
of projection degrees are \((8,8)\) and \((9,57)\).
The special components map isomorphically to the graphs of \(F\) and
its transpose in the first case, and to these two graphs and
\(\Gamma_{F^2}\) in the second. Both generic projections ramify in
both examples. On the proper geometric generic target, the compatible
finite \'etale covers are exactly those trivialized by \(\mathcal Y\).
The first example attains the bound in Corollary~\ref{cor:crossing} with
\(U=X\).
\end{theorem}

\begin{proof}
Take \(\mathcal Y\) to be the smooth projective double cover of
\(\mathbb P^1_R\) given by \(y^2=1+x^8\); the branch points are simple
in both fibres, and the genus is three. The involution
\(\iota(x,y)=(-x,-y)\) acts freely: away from \(0,\infty\) this follows
on the base, and at \(0,\infty\) it exchanges the two points
(use \(y/x^4\) at infinity). Let \(\mathcal X=\mathcal Y/\langle\iota\rangle\).
It is smooth and proper of genus two by \'etale descent and
Riemann--Hurwitz. Write \(\mathcal S=\mathcal Y\times_R\mathcal Y\) and
let \(j=(\iota,\iota)\). Let \(H_0\) be the pullback of
\(\mathcal O_{\mathbb P^1}(1)\) to \(\mathcal Y\), and
\(\mathcal B=H_0^4\boxtimes H_0^4\).

The choice of exponent eight serves two purposes. It equals
\(7+1\), so the equation of the curve turns the product of the
two ordinate functions on a Frobenius graph into a fourth power.
Also the exponent four in the coordinate \(y/x^4\) is even,
which makes the involution free at infinity.
In the special surface, denote the Frobenius on \(\mathcal Y_{\F_7}\)
by \(F_Y\).
The section \(yw-(1+xz)^4\) of \(\mathcal B_{\F_7}\) cuts out
\(D_0=\Gamma_{F_Y}+\Gamma_{F_Y}^{\mathrm t}\).
Indeed \(y y^7=(1+x^8)^4\) on the first graph, and similarly on the
other. Their two projection degrees sum to \((8,8)\), precisely
those of the divisor of the section, leaving no residual component.
The graphs meet transversely at \(Y(\F_{49})\).
For a third component \(A=\Gamma_{F_Y^2}\), pull \(D_0\) back by
\((F_Y,\mathrm{id})\): the first graph pulls back to \(A\) and the
second to \(7\Delta\), with \(\Delta\) the diagonal. Thus a lift of
\(\mathcal O(D_0+A)\) to \(\mathcal S\) is
\[
             \mathcal L
              =\mathcal B\otimes
                  (H_0^{28}\boxtimes H_0^4)(-7\Delta).
\]
For \(D_0\) alone use \(\mathcal L=\mathcal B\).

We spell out the lifting argument. The bundles are \(j\)-linearized,
and the special section may be taken invariant by changing the sign
of the linearization, since its divisor is invariant. On the special
surface \(H^1(\mathcal B_{\F_7})=0\) by K\"unneth and the degree
\(8>2g(Y)-2\). For the three-component case the exact sequence
\(0\to\mathcal B_{\F_7}\to\mathcal L_{\F_7}\to\mathcal L|_A\to0\)
gives \(H^1(\mathcal L_{\F_7})=0\) as well: the degree of the last
line bundle is \(8(1+49)+49(2-2g(Y))=204\).
Finiteness and Nakayama applied to the sequence of multiplication
by seven give surjectivity of restriction on global sections.
Since two is invertible, restriction is also surjective on invariants.

The special linear system is basepoint free and separates pairs
of points. In the two-component case use very ampleness of
\(H_0^4\) on each factor. In the three-component case use the subsystem
\(\mathcal B_{\F_7}\) off \(A\), the complete system of \(\mathcal L|_A\)
on \(A\), and the subsystem again to adjust the value off \(A\)
when the two points lie on different loci. This permits independent
values at the two points of each free \(j\)-orbit, so averaging
gives basepoint freeness of the invariant system. The same holds
generically by surjectivity of restriction and properness of the
base locus. To see the Bertini step directly, let \(V_0\) be the
space of invariant generic sections. The incidence variety of pairs
\((z,[s])\) with \(s(z)=0\) is the projective bundle of lines in
the kernel of the surjective evaluation map
\(V_0\otimes\mathcal O\to\mathcal L\) on the generic surface.
It is smooth, and its projection to \(\mathbb P(V_0)\) is dominant
since the line bundle has positive degree on a ruling. Generic
smoothness in characteristic zero gives smooth general members.
Lifts of the specified special section contain a
translate of seven times a full \(R\)-lattice in the generic
invariant space and are Zariski dense there. We choose such a lift
with smooth generic member.

Its zero scheme \(\mathcal T\) is flat since the special section is
regular, and the special divisor is geometrically reduced and
connected (the graphs share a rational point). Semicontinuity of
\(h^0(\mathcal O)\) gives geometric connectedness generically.
The total space is normal: it is a Cartier divisor in a regular
scheme, regular in codimension one by generic smoothness and
reducedness at the generic points of the special fibre. The
projections are finite since they are proper and no component of
either fibre is contracted. Set \(\mathcal C=\mathcal T/\langle j\rangle\).
The free quotient preserves the asserted properties. Each graph
descends to the indicated graph on \(\mathcal X\), and specialization
gives the degrees. The two natural maps
\(\mathcal T\to\mathcal C\times_{\mathcal X}\mathcal Y\) are
isomorphisms, one for each projection: they are equivariant maps
of double torsors over \(\mathcal C\).

For completeness the intersection numbers upstairs are
\(D_0^2=128\), \((D_0+A)^2=128+800-196=732\), using the
external product class for \(D_0\) and the graph normal bundle
for \(A\). The canonical degree on either curve is four times
the sum of its projection degrees. Adjunction, passage down the
\'etale quotient, and Riemann--Hurwitz give
\[
\begin{array}{c|r|r|r|r}
 (\deg s,\deg t)&g(T)&g(C)&R_s&R_t\\ \hline
 (8,8)&97&49&80&80\\
 (9,57)&499&250&480&384 .
\end{array}
\]

To classify the covers, work on the geometric generic fibre.
The curve \(T\subset Y\times Y\) is smooth with \(T^2>0\);
\(\pi_1^\et(T)\to\pi_1^\et(Y\times Y)\) is surjective.
Here is the intersection argument. In any connected finite
\'etale cover of \(Y\times Y\), the components of the inverse
image of \(T\) are smooth and disjoint. The normal bundle of any
such component is the pullback of the normal bundle of \(T\);
its degree is therefore positive. Two disjoint positive classes
contradict the Hodge index theorem. Hence the inverse image is
connected in every such cover. If \(Z\to X\) is compatible,
pull the isomorphism back to \(T\): the two covers pulled back
from \(Z|_Y\) along the factors of \(Y\times Y\) then restrict
to isomorphic covers. Surjectivity makes the two covers on the
product isomorphic. Restriction to one factor shows that \(Z|_Y\)
is trivial. Conversely a cover trivialized by \(Y\) is obtained
from the double torsor by a finite \(\Z/2\Z\)-set, and the two
torsor identifications above give compatibility.

Finally we compute the first bound. In \(\F_{49}\), \(x^8\) is
the norm to \(\F_7\); eight \(x\) have norm \(-1\), and nonzero
elements of \(\F_7\) are squares in \(\F_{49}\). Including infinity
gives \(\#Y(\F_{49})=2(49-8)+8+2=92\). Thus the free diagonal
quotient has \(N=46\). The genus-two quotient has affine equation
\(v^2=u(1+u^4)\), with \(u=x^2\), \(v=xy\), and one point at
infinity. Write \(\chi\) for the quadratic character of \(\F_{49}\),
extended by zero. The nonzero \(u\) map four-to-one onto
\(\mu_{12}\) by \(u\mapsto a=u^4\), and \(\chi(u)=a^6\), identifying
the signs. For \(a^6=1\) the contribution to
\(\sum_u\chi(u(1+u^4))\) is \(20\). For \(a^6=-1\), one has
\(a^7=-a\) and \(N_{\F_{49}/\F_7}(1+a)=1-a^2\).
The values of \(a^2\) are \(3,5,6\), each twice, and the
quadratic characters of \(1-a^2\) in \(\F_7\) are \(-1,-1,1\).
This gives a further \(8\), and \(M=49+1+28=78\). Now \(L=14\) and
the index bound is \((78-14)/(46-14)=2\).
The nontrivial compatible double cover forces index at least two,
so equality holds.
\end{proof}

\end{document}